\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp shrinkage threshold against re-entry},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G10, 90C20, 90C31; arXiv: q-fin.PM, math.OC},
  pdfkeywords={mean-variance portfolios, correlation shrinkage, position limits, quadratic programming}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{portfolios}{6}{%
  \textbf{[MISSING VAL: #1]}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{portfolios}{six}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[Sharp shrinkage threshold against re-entry]{Sharp shrinkage threshold against re-entry}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 23, 2026}

\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/sharp-shrinkage-threshold-against-re-entry}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
An asset can leave a mean-variance portfolio and return as the investor gives more weight to expected return. Even a single zero between positive weights counts. For $n\ge 3$ equal-volatility assets with full investment, no short sales and a common cap $1/(n-1)\le c<1$, we determine exactly which identity shrinkages $0<\delta\le 1$ prevent re-entry for every correlation matrix and return vector. Except for three assets capped at one half, the safe values form a closed interval with an explicit positive left endpoint. At and above it, an asset at zero stays there as the positive return parameter increases. Below it we construct portfolios whose first weight vanishes at exactly one positive time. For three assets with $1/2<c<2/3$ we use planar vectors or an identity mixture. In all other nonexceptional cases we use a symmetric construction. In the exceptional case every allowed shrinkage is safe. Companion page and archive: \url{https://mathdiscoveries.org/results/sharp-shrinkage-threshold-against-re-entry}.
\end{abstract}

\maketitle

\section{When a position returns}\label{sec:model}
Sampling a portfolio path can miss an isolated zero. We ask how much of the identity matrix must be mixed into a correlation matrix to rule out even this brief absence.

Take $n\ge3$ assets of equal volatility, a real symmetric positive semidefinite matrix $R$ with unit diagonal, and arbitrary returns $\mu\in\mathbb R^n$. Write
\[
 S=\delta I+(1-\delta)R,\qquad 0<\delta\le1.
\]
For a common cap $1/(n-1)\le c<1$, choose
\[
 w(t)=\arg\max_{0\le w_j\le c,\ \sum_j w_j=1}
 \bigl(t\mu^\top w-w^\top Sw/2\bigr).
\]
Here $t>0$ measures the weight on return. Call $\delta$ safe if for every $R,\mu$ and every asset there are no three increasing positive times at which its weights are positive, zero and positive, respectively.

\begin{theorem}[Sharp threshold]\label{thm:safe}
Put $m=\lceil1/c\rceil-1$, $r=1-mc$, $f=n-1-m$. Define
\[
 \Theta=\begin{cases}
 f(2/r-4)&\text{in A},\\
 f/(4r^2)&\text{in B},\\
 (1-r)^2/(2r^2)&\text{in C}.
 \end{cases}
\]
Case A means $r\le1/4$ or both $f=1$ and $r\le1/3$.
Case B means $f\ge2$ and $r>1/4$. Case C means $f=1$ and $r>1/3$.
Outside $(n,c)=(3,1/2)$, safety is equivalent to
$\delta\ge\Theta/(1+\Theta)$. At the exceptional pair every allowed $\delta$ is safe. For $c\ge3/4$ the equivalent test is full shrinkage or $\delta/(1-\delta)\ge(n-2)(4c-2)/(1-c)$.
\end{theorem}

\begin{corollary}[Large caps]\label{thm:large}
For $3/4\le c<1$, $\Theta=(n-2)(4c-2)/(1-c)$. Full shrinkage is safe and for $0<\delta<1$ safety is equivalent to the odds bound above.
\end{corollary}
\begin{corollary}[Least safe value]\label{thm:least}
Outside the exceptional pair the threshold is attained and is the least safe value. For fixed $n\ge3$ the infimum of safe shrinkages tends to one as $c$ increases to one.
\end{corollary}

We prove a stronger conclusion on each side. Above the cutoff, including equality, zeros persist outside the exception. Below it a single isolated zero suffices to defeat safety. First, we remove one asset and track the marginal gain from restoring it, even at times when every remaining held asset is at its cap. Second, we bound the slope of this gain in reciprocal time and choose correlations for which the gain touches zero when a constraint changes.

\section{The reduced portfolio}\label{sec:reduced}
\begin{lemma}[Existence]\label{thm:exists}
Even without $c<1$, for $c\ge1/(n-1)$ the matrix $S$ is positive definite and the optimum exists uniquely for every real $t$.
\end{lemma}
Indeed $S\succeq\delta I$. The uniform allocation belongs to the compact feasible set and the objective is strictly concave. With one asset removed the same argument applies to the remaining assets.

\begin{lemma}[Residual budget]\label{thm:ranges}
In the stated cap range, $m\ge1$, $0<r\le c$, $r\le1/2$ and $f\ge1$.
\end{lemma}
This follows from $m<1/c\le m+1$, $m\le n-2$ and $r\le c\le mc=1-r$.
\begin{lemma}[Branches]\label{thm:cases}
The three cases in Theorem~\ref{thm:safe} exhaust the range and give the displayed positive values of $\Theta$. Case C forces $n=3$ and $1/2\le c<2/3$.
\end{lemma}
Indeed in A we have $2/r-4\ge2$. The remaining alternatives split at $f=1$, where $m=n-2$ implies $r\le1/(n-1)$. This proves the assertion.

For $\delta<1$ use odds $\theta=\delta/(1-\delta)$, matrix $H=\theta I+R$ and time $\tau=(1+\theta)t$. This scales the objective by a positive constant. For $\delta=1$ use $H=I$ and $\tau=t$.
Fix $i$ and let $v$ solve the problem with $v_i=0$. With $g=\tau\mu-Hv$, $P=\{j:v_j>0\}$ and $s=1/\tau$, define
\[
 \Gamma(s)=s(g_i-\min_{j\in P}g_j).
\]
Then $w_i(t)=0$ exactly when $\Gamma(s)\le0$. Indeed a feasible vector is optimal precisely when moving mass from any positive coordinate to any coordinate below its cap gives nonpositive directional derivative. Necessity follows by small transfers. For sufficiency decompose the displacement to any competitor into such transfers and apply concavity. Only transfers into $i$ remain to check at $v$.

Let $U$ and $F$ be the capped and strictly interior coordinates among the remaining assets. With these sets fixed, equality of the free gradients and the budget determine $v$ affinely in $\tau$ by positive definiteness on the budget tangent space. Without free coordinates $v$ is constant. The transfer inequalities and bounds then cut out an interval, possibly a point. There are finitely many patterns. Compactness and uniqueness give continuity by taking limits of optimizers.
At a boundary the limiting positive set can only shrink relative to the adjacent open piece. If $F$ is nonempty, its constant positive total mass ensures that some free coordinate remains positive at the endpoint. Its gradient realizes the minimum throughout the piece and hence at the endpoint. For empty $F$ the support is unchanged up to the endpoint. Thus $\Gamma$ is continuous.

\section{Bounding the slope and attaining the bound}
\begin{theorem}[One-way exit]\label{thm:exit}
Outside the exceptional pair, for $\Theta/(1+\Theta)\le\delta\le1$, every $R,\mu,i$ and $t\ge t_0>0$, $w_i(t_0)=0$ implies $w_i(t)=0$.
\end{theorem}
On an open piece write $v=b+\tau d$, $u=|U|$, $p=|F|$ and $\rho=1-uc$. If $p>0$, $b$ equals $c$ on $U$, vanishes elsewhere off $F$, and sums to $\rho$ on $F$. Its free entries may be negative. Equating constant terms of the free gradients gives $(Hb)_j=q$ on $F$. Thus the slope in $s$ is $q-(Hb)_i$. At a fully capped vertex the gap is the maximum of affine functions, one per positive coordinate. For each slope designate that coordinate as the sole free one, leaving $u=m$, $\rho=r=c$. This gives the same formula. For $H=I$ it yields $\rho/p>0$.

Otherwise represent $R$ by unit Gram vectors $z_j$. Put $Z=\sum b_jz_j$, $y=\|Z\|$, $h_j=z_j\cdot Z$ and let $\bar h$ be the free mean. Since $q=\theta b_j+h_j$ on $F$, the slope is at least $\theta\rho/p-(y-\bar h)$. Moreover
\[
 \sum_F b_jh_j=\rho\bar h-\theta^{-1}\sum_F(h_j-\bar h)^2.
\]
Consequently $y^2\le(1-\rho)y+\rho\bar h$. If $y>0$ set $x=1-\bar h/y\in[0,2]$. Then
\[
 y-\bar h\le x(1-\rho x)\le\rho G(\rho),
 \quad G(a)=\begin{cases}2/a-4&a\le1/4,\\1/(4a^2)&a>1/4.\end{cases}
\]
The quadratic peaks at the right endpoint for $\rho\le1/4$ and at $x=1/(2\rho)$ otherwise. Equality in the variance estimate asks that the free projections agree. Equality in the capped estimate asks that all capped vectors point along $Z$. These requirements suggest the construction below. The bound also holds for $y=0$. Writing $j=m-u\ge0$ gives $p\le f+j$ and $\rho=r+jc\ge(1+j)r$. Since $aG(a)$ decreases on $(0,1]$,
$pG(\rho)\le(f+j)G(r)/(1+j)\le fG(r)$.

Only $f=1$, $r>1/4$ needs improvement. For $u=m$ the sole free coordinate $l$ has $b_l=r$. Squaring $\|Z-rz_l\|\le1-r$ yields
\[
 y-h_l\le\min\{2y,((1-r)^2-(y-r)^2)/(2r)\}.
\]
For $r\le1/3$ split at $y=1-2r\ge r$. The first bound below and the decreasing second bound above give $2(1-2r)$. Otherwise use $(1-r)^2/(2r)$. Both give $\rho\Theta$. For $u<m$ we have $n=3$ or $4$. In three dimensions $\rho=1$ and $pG(\rho)\le1/2\le\Theta$. In four, $r\le1/3$ and $\Theta\ge2$. For $j=1$, $\rho=(1+r)/2>5/8$ gives $pG(\rho)\le32/25$ and for $j=2$ the bound is $3/4$. Hence all slopes are nonnegative for $\theta\ge\Theta$. Increasing time decreases $s$, so a nonpositive gap stays nonpositive.

\begin{theorem}[Exceptional cap]\label{thm:exception}
For three assets capped at one half, any allowed shrinkage, correlation matrix, returns and asset give a held-time set that is empty, $(0,b)$ for $b>0$, or $(a,\infty)$ for $a\ge0$.
\end{theorem}
The reduced weights are both one half. The two corresponding entries of $Hv$ coincide by symmetry and equal diagonals. Thus the two affine functions giving the gap have equal slopes. Their maximum is affine and its positive set in reciprocal time gives precisely the alternatives.

\subsection{An isolated zero}
In both constructions $0<\delta<\Theta/(1+\Theta)$, so $0<\theta<\Theta$. We single out the first asset.
\begin{theorem}[Symmetric construction]\label{thm:one}
In A or B let the next $m$ assets form $U$ and the last $f$ form $F$. Set $k=-1$ for $f=1$, otherwise $k=\max\{-1,1-1/(2r)\}$. Give the first asset and $U$ a common unit vector $e$. For $f=1$ use $-e$ on $F$. Otherwise use $ke+\sqrt{1-k^2}\,x_j$ with $x_j$ a centered regular unit simplex perpendicular to $e$. The Gram matrix is a correlation matrix. Put
\[
 \eta=(1-r+rk)(1-k)-\theta r/f,\qquad T=\eta+\theta c.
\]
With returns $\eta/T$ on the first asset, one on $U$ and zero on $F$, its first weight vanishes only at $t_*=T/(1+\theta)>0$ and is positive at all other positive times.
\end{theorem}
Indeed $-1\le k\le0$ and substitution gives $\eta=r(\Theta-\theta)/f>0$. By symmetry the reduced weights are $x$ on $U$ and $y=(1-mx)/f$ on $F$. For $f\ge2$ such vectors exist by normalizing the centered coordinate vectors in $\mathbb R^f$. Their mutual inner product is $-1/(f-1)$, so distinct members of $F$ have correlation $k^2-(1-k^2)/(f-1)$. Their transverse components cancel. This explains why the singleton requires its own rule even for $1/4<r\le1/3$.
The objective derivative along this segment is $m$ times
\[
 D=\tau-\theta(x-y)-(1-k)(mx+k(1-mx)).
\]
This decreases strictly in $x$, is positive at $(x,\tau)=(0,0)$ and equals $\tau-T$ at $c$. Its zero $X=A+B\tau$ has $A,B>0$. The optimum clips $X$ to $[L,c]$ where $L=\max\{0,(1-fc)/m\}$. After $T$, including equality, the minimizing gradient is on $F$ and $\Gamma=\eta/T-s\eta$. Before $T$, if $L<c$, a coordinate of $U$ is free. Its Gram vector agrees with the first, so
$\Gamma=\eta/T-1+\theta\max\{sL,sA+B\}$.
This increases strictly with $s$ and is zero at $1/T$. If $L=c$, the reduced point is fixed and the same expression using $sc$ applies before $T$ since $D<0$. The gap is therefore positive on both sides.

\begin{theorem}[Planar construction]\label{thm:two}
For $n=3$, $1/2<c<2/3$, put $a=c/(2r)$. Then $1/2<a<1$ and $2a(1-a)<2a^2=\Theta$. For $\theta>2a(1-a)$ use the Gram matrix $R_0$ of unit vectors at angles $0,\alpha,2\alpha-\pi$ where $\cos\alpha=a$ and $0<\alpha<\pi/3$. Put
\[
 \eta=r(2a^2-\theta),\quad T=(2c-1)(1+a+\theta).
\]
With returns $(\eta/T,1,0)$ the first weight vanishes only at $T/(1+\theta)>0$ among positive times. For $\theta\le2a(1-a)$ take any $2a(1-a)<\theta'<2a^2$. Use the same returns and time evaluated at $\theta'$ and correlation matrix $bI+(1-b)R_0$ with $b=(\theta'-\theta)/(1+\theta')$. The conclusion is unchanged.
\end{theorem}
The off-diagonal entries in row order are $a,1-2a^2,-a$. At reduced weights $(0,x,1-x)$ the last two gradients differ by $\tau-(2x-1)(1+a+\theta)$. Thus $x$ rises from one half with slope $1/(2(1+a+\theta))$ until it reaches $c$ at $T$. Thereafter $(Hv)_1-(Hv)_3=\eta$ by $c=2ar$, so $\Gamma=\eta/T-s\eta$. Before $T$ the minimum is attained at the second asset and
\[
 (Hv)_2-(Hv)_1=x(\theta+2-2a^2)-(1-a)(1+2a).
\]
Hence the reciprocal-time slope is $\theta/2-a(1-a)>0$. Continuity proves the isolated zero. For the mixture $0<b<1$ and $(\theta I+bI+(1-b)R_0)/(1+\theta)=(\theta'I+R_0)/(1+\theta')$, proving the assertion in original time.

These constructions prove necessity. Together with the exit and exceptional results they prove Theorem~\ref{thm:safe}. For $c\ge3/4$ we have $m=1$, $f=n-2$ and $r=1-c\le1/4$. Substitution gives the odds bound, which tends to infinity as $c$ tends to one. This proves both corollaries.

\section{Two exact checks}
\begin{proposition}[Four assets]\label{thm:four}
For $c=1/2$, $m=1,r=1/2,f=2,\Theta=2$, the cutoff is $2/3$. Use $\delta=1/2$, Gram vectors $(e,e,h,-h)$ for orthonormal $e,h$, and returns $(1/3,1,0,0)$. At $t=1/4,3/8,1/2$ the respective optima are
\[
 (1,9,7,7)/24,\quad(0,2,1,1)/4,\quad(1,15,7,7)/30.
\]
Thus half shrinkage is unsafe.
\end{proposition}
\begin{proposition}[Three assets]\label{thm:three}
For $c=3/4$ the cutoff is $4/5$. Use $\delta=3/4$, vectors $(e,e,-e)$ and returns $(0,12,-1)$. Then $S$ has unit diagonal and off-diagonals $1/4,-1/4,-1/4$ in row order. At $t=1/40,1/20,3/40$ the respective optima are
\[
 (23,91,56)/170,\quad(0,3,1)/4,\quad(1,\,150,49)/200.
\]
Thus three quarters is unsafe.
\end{proposition}
For four assets put $z=w_1$, $x=w_2$. Symmetry gives $w_3=w_4=(1-z-x)/2$. The free gradients give $z=1/8-t/3$, $x=1/8+t$ until $x$ reaches $1/2$, then $z=4(t-3/8)/15$. Both pieces pass the transfer test on their parts of $[1/4,1/2]$. For all \val{portfolios} portfolios, \texttt{python3 compute.py} checks budget, bounds and transfers over the rationals.

\subsection{Relation to earlier work}
An asset can leave a long-only frontier and return. Schmelzer~\cite{solver} reports this explicitly in his long-only experiment. Pang, Kaneko and Hallman~\cite{pkh} already pose the capped problem with individual limits in their technical report (ADA046395, equation (2.1)) and compare algorithms for solving it.

For fixed $S$, a sufficient test for one-way exit follows from Theorem~3.2 of Gonz\'alez-Sanz, Nutz and Riveros Valdevenito~\cite{gnr} when its two conditions, stated below, hold. They can fail at a safe shrinkage, so the test does not give the sufficiency half, which we prove through the entry gap $\Gamma$. Completing the square projects $tS^{-1/2}\mu$ onto the feasible set transformed by $S^{1/2}$. If the nearest point to zero lies in the relative interior and each nonempty face contains the minimum-norm point of its affine hull, every face reached persists. This implies one-way exit. Failure on an upper face need not imply re-entry. Our contribution is the exact worst case over all correlation matrices and witnesses positive on both sides of a zero below the cutoff.

For parametric linear complementarity, Cottle~\cite{cottle} asks when every coordinate is nondecreasing for every direction and nonnegative start. Megiddo~\cite{megiddo} treats continuous selections and characterizes monotonicity in every direction for a fixed regular pair. Here weights may rise and fall. Only their zeros matter.

For standardized predictors with invertible Gram submatrices, equation (36) of \cite{lasso} tests inverse Gram row sums over subsets and signs. Theorem~1 of \cite{cla} relates paths where gross exposure decreases strictly. Our budget fixes it. Algorithms for parametric programs~\cite{mp} and individual frontiers~\cite{walk,software} track active sets. An asset can return in a different partition. Support inclusion in regularized transport~\cite{ot} concerns smooth marginals and small separated parameters. Our cutoff assumes equal volatilities and a common cap. It gives no portfolio recommendation.

\paragraph{Reading the Lean files.}
Lean numbers assets from zero. For definitions and cases (a)--(c) see Section~\ref{sec:model} (A--C), for odds Section~\ref{sec:reduced}, for exceptional holding sets Theorem~\ref{thm:exception} and for W1 and W2 Theorems~\ref{thm:one} and~\ref{thm:two}.
\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L} ($214$ public declarations axiom-checked in the sealed snapshot; $213$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 12/12 exact (automated check only). Witnesses (ShrinkageThresholdReentryUnderPositionL/axioms.out): 10 of 10 binder-inhabitation checks and 1 standalone sanity check checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $24$ definitions, $12$ theorem signatures), $10$ of $10$ binder-inhabitation checks and $1$ standalone sanity check checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/sharp-shrinkage-threshold-against-re-entry}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}25-\allowbreak{}000215}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:safe}: Sharp threshold & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}reentry\_\allowbreak{}shrinkage\_\allowbreak{}threshold} \\
Corollary~\ref{thm:large}: Large caps & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}large\_\allowbreak{}limits} \\
Corollary~\ref{thm:least}: Least safe value & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}least\_\allowbreak{}safe\_\allowbreak{}shrinkage} \\
Lemma~\ref{thm:exists}: Existence & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}exists\allowbreak{}Unique\_\allowbreak{}is\allowbreak{}Opt} \\
Lemma~\ref{thm:ranges}: Residual budget & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}parameter\_\allowbreak{}ranges} \\
Lemma~\ref{thm:cases}: Branches & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}theta\_\allowbreak{}cases} \\
Theorem~\ref{thm:exit}: One-way exit & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}one\_\allowbreak{}way\_\allowbreak{}exit} \\
Theorem~\ref{thm:exception}: Exceptional cap & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}exceptional\_\allowbreak{}held\allowbreak{}Times} \\
Theorem~\ref{thm:one}: Symmetric construction & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}witness\_\allowbreak{}one} \\
Theorem~\ref{thm:two}: Planar construction & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}witness\_\allowbreak{}two} \\
Proposition~\ref{thm:four}: Four assets & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}four\_\allowbreak{}asset\_\allowbreak{}instance} \\
Proposition~\ref{thm:three}: Three assets & Lean Kernel & \texttt{Shrinkage\allowbreak{}Threshold\allowbreak{}Reentry\allowbreak{}Under\allowbreak{}Position\allowbreak{}L.\allowbreak{}three\_\allowbreak{}asset\_\allowbreak{}instance} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}